\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1.07in,vmargin=1.06in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!55!black]{hyperref}
\hypersetup{pdftitle={Model companions of fields with finitely generated group actions},
  pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbf F}
\newcommand{\Z}{\mathbf Z}
\newcommand{\tc}[1]{#1\text{-}\mathrm{TCF}}
\newcommand{\sep}{\mathrm{sep}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\cd}{cd}
\DeclareMathOperator{\GL}{GL}
\title{Model companions of fields with finitely generated group actions}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $G$ be a finitely generated group. We prove that the theory of fields
with an action of $G$ by automorphisms has a model companion if and only
if $G$ is finite or free. This answers a question of Beyarslan and Kowalski.
The same classification holds in each fixed positive characteristic.
More generally, if an arbitrary group $G$ admits a model companion
for its field actions, every infinite finitely generated subgroup is free. The proof realizes extensions of
$G$ by compact elementary abelian groups as actions on Galois extensions.
In the presence of an infinite finitely generated subgroup, a uniform
bound on the number of cyclic extensions of each prime degree then
forces second cohomology with dual coefficients to vanish. Additive
equations supply the finite presentation needed to deduce projectivity
of the augmentation ideal.
\end{abstract}

\section{Introduction}

A $G$-field is a field $K$ equipped with a homomorphism $G\to\Aut(K)$.
We use the language of rings with a unary function symbol for each
$g\in G$. We allow a kernel in the action. A $G$-field is
\emph{existentially closed} (e.c.) if each finite system of equations
and inequations in elements and their translates, with parameters from
$K$, that has a solution in a $G$-field extension already has one in $K$.
Write $\tc{G}$ for the model companion of the theory of $G$-fields
when it exists.

For one automorphism, existential closedness gives the theory ACFA.
Several automorphisms can also be chosen freely, whereas even a pair of
commuting automorphisms presents an obstruction. Which systems of
group relations allow a first-order axiomatization of existential
closedness? Beyarslan and Kowalski asked whether freeness is necessary
for every infinite finitely generated acting group
\cite[Question~4.6]{BK}.

\begin{theorem}\label{th:main}
Let $G$ be a finitely generated group. The theory of $G$-fields has a
model companion if and only if $G$ is finite or free. For each prime
$p$, the same equivalence holds for the theory of $G$-fields of
characteristic $p$.
\end{theorem}

The positive cases are known. See Sj\"ogren \cite[Section~7]{Sj}
and Hoffmann and Kowalski \cite[Theorem~2.10]{HK}.
We prove necessity in a form that also addresses the subgroup question
of Beyarslan and Kowalski \cite[Question~4.8]{BK}.

\begin{theorem}\label{th:local}
Let $G$ be any group and let $p$ be a prime. Suppose the e.c.\ $G$-fields
of characteristic $p$ form an elementary class. Then every infinite
finitely generated subgroup of $G$ is free.
\end{theorem}

\begin{corollary}\label{cor:local}
If $\tc{G}$ exists, then $\tc{H}$ exists for every finitely generated
subgroup $H\le G$. Moreover, $G$ is locally finite or locally free.
The same conclusions hold with the characteristic fixed at any prime $p$ throughout.
\end{corollary}

Indeed, the theory of $G$-fields is inductive. Every $G$-field embeds
in an e.c.\ one, and the model companion exists precisely when the e.c.\ models
form an elementary class, in which case it axiomatizes that class.
These standard facts apply also with the characteristic specified.
One can make the theory universal by adjoining an inverse function
with $0^{-1}=0$. Since field extensions preserve characteristic,
elementarity in unrestricted characteristic implies elementarity in
each characteristic. Thus Theorem~\ref{th:local} gives the necessity
in Theorem~\ref{th:main} and, with the positive cases, the assertion
about $\tc{H}$. If $G$ contains an infinite finitely generated subgroup
$H_0$, every finite subset $X$ of $G$ lies in the free group
$\langle H_0,X\rangle$. By Nielsen--Schreier, $\langle X\rangle$ is free.

\subsection*{Previous obstructions}

Beyarslan and Kowalski \cite[Theorem~3.7]{BK} proved nonexistence
for finitely generated $G$ when the kernel of the universal Frattini
cover of the profinite completion $\widehat G$ is not small, i.e., has
infinitely many open subgroups of some fixed index. Their results
settle the virtually free and nilpotent cases
\cite[Corollaries~3.8 and~4.3]{BK}, correcting the earlier claim for
virtually free groups \cite{Corr}. For groups without nontrivial
finite quotients this kernel is trivial \cite[Remark~4.7]{BK}.

Yanagawa \cite[Theorem~7.2]{Y} proved nonexistence whenever $G$
contains a Baumslag--Solitar subgroup $\mathrm{BS}(m,n)$ with
$mn\ne 0$, with no finiteness assumption on $G$. His argument uses
a cyclotomic refinement of Hrushovski's obstruction for two commuting
automorphisms and passes to subgroups using existential closedness
in regular extensions. Theorem~\ref{th:local} allows any infinite
finitely generated nonfree subgroup as an obstruction. For instance,
it rules out infinite finitely generated torsion groups with no
nontrivial finite quotients. Such groups contain no Baumslag--Solitar
subgroup, since each $\mathrm{BS}(m,n)$ maps onto $\Z$.
Our proof uses existential closedness in algebraic extensions as well
as regular ones. For the distinction see \cite[Remark~4.9]{BK} and \cite{Mel}.

Finite generation matters for the classification.
For example, the Pr\"ufer group $C_{\ell^\infty}$ admits a model
companion for its field actions, while the countable direct sum of
copies of $C_\ell$ does not, by the classification for torsion abelian
groups \cite[Theorem~1.1]{Tor}. Both are locally finite.

\subsection*{The argument}

Under the hypothesis of Theorem~\ref{th:local}, fix an infinite
finitely generated subgroup $H\le G$. We will show that $H$ is torsion-free and that
$\cd_{\F_p}H\le 1$. Dunwoody's theorem will then give freeness.
There are two uses of first-order compactness.

First, in characteristic $p$, linear equations over $\F_p[G]$ can be
solved in additive groups of field extensions whenever they can be
solved in module extensions. Compactness then gives a finite presentation of the augmentation
ideal of $\F_p[H]$.

Second, for each prime $\ell$, compactness bounds the ranks of
elementary abelian $\ell$-quotients of the absolute Galois groups
of e.c.\ $G$-fields. We use the boundedness argument of
\cite[Lemma~3.5 and Theorem~3.7]{BK}. The new step is to test this
bound on \emph{every} extension of the discrete group $G$ by a compact
dual module $M^*$ over $\F_\ell$. It forces each class in
$H^2(G,M^*)$ to come from a submodule of uniformly bounded dimension.
We embed $M$ in a module $N$ so that restriction from $N^*$ to $M^*$
kills every such small submodule and still induces a surjection on
second cohomology. This proves vanishing. We pass to subgroups by
induction of modules, keeping the field action throughout on $G$.
Varying $\ell$ excludes torsion, and taking $\ell=p$ lets us use the
finite presentation from the first step.

\section{Additive equations and finite presentation}\label{sec:add}

Throughout Sections~2--5 all $G$-fields have characteristic $p$, and
we assume that the e.c.\ ones form an elementary class. Put $k=\F_p$
and $R=k[G]$ in this section. We use left modules.

Eklof and Sabbagh \cite{ES} related model completion for modules to
coherence of the coefficient ring. We derive coherence of $R$ by
realizing module extensions of the additive group $K^+$ of a $G$-field
inside field extensions.

\begin{lemma}\label{lem:real}
If $K^+\subseteq V$ is an inclusion of $R$-modules, there is a
$G$-field extension $L/K$ and an $R$-linear embedding $V\to L^+$
over $K^+$. Every $R$-module embeds in the additive group of an
e.c.\ $G$-field.
\end{lemma}

\begin{proof}
Take a $k$-basis $(v_j)_{j\in J}$ of a vector space complement of
$K^+$ in $V$. Represent $a+\sum c_jv_j$ by $a+\sum c_j X_j$
in the polynomial ring $K[X_j:j\in J]$. For $g\in G$, act on
coefficients by $g$ and send $X_j$ to the polynomial representing
$gv_j$. These substitutions act as prescribed on every represented
vector, since $g$ fixes $k$. Consequently they satisfy the group law
on the ring generators and are automorphisms. Take the fraction field.
For the last assertion apply the construction to $k^+\oplus V$ with
trivial action on $k$, and pass to an e.c.\ extension.
\end{proof}

\begin{proposition}\label{prop:fp}
For every subgroup $H\le G$, each finitely generated left ideal of
$k[H]$ is finitely presented as a left module.
\end{proposition}

\begin{proof}
First take $H=G$. Let $u_1,\ldots,u_d\in R$, and let
$S$ be the kernel of $R^d\to R$ given by $e_i\mapsto u_i$.
For an e.c.\ $G$-field $K$ and $b\in K^d$ we claim that
\begin{equation}\label{eq:linear}
  \exists x\in K\quad \bigwedge_{i=1}^d u_i x=b_i
  \quad\Longleftrightarrow\quad
  \sum_{i=1}^d a_i b_i=0\quad\text{for all }a\in S .
\end{equation}
Here $u x$ for $u=\sum_g c_g g$ means $\sum_g c_g g(x)$.
Necessity follows by applying each relation to $x$. For sufficiency
form the module
\[
 V=(K^+\oplus R x)\big/\sum_i R(u_i x-b_i).
\]
Any combination of the defining relations whose $x$-coefficient
vanishes has coefficient tuple in $S$, so its constant term also
vanishes. Thus $K^+$ embeds in $V$. Lemma~\ref{lem:real} gives a
solution in a field extension, and existential closedness gives one
in $K$.

Each individual equation on the right of \eqref{eq:linear} is first
order. Name $b$ by constants and add to the theory of the e.c.\ $G$-fields
all these equations and the negation of the left side. Inconsistency
and compactness give a finite $S_0\subseteq S$ whose equations suffice.
Embed $R^d/\langle S_0\rangle_R$ in the additive group of an e.c.\ $G$-field
and take $b_i$ to be the images of the $e_i$. The equations for $S_0$
hold, so all equations for $S$ hold. Injectivity gives
$S=\langle S_0\rangle_R$.

Now take $u_i\in k[H]$ and write $S_H$ for their relation module over
$k[H]$. Since $R$ is free as a right $k[H]$-module, their relation
module over $R$ is $R\otimes_{k[H]}S_H$. Choose a finite generating
set for this induced module. Only finitely many elements of $S_H$
occur in tensor expressions for these generators. They generate $S_H$,
since induction is exact and detects nonzero modules.
\end{proof}

If $s_1,\ldots,s_d$ generate $H$, the identities $uv-1=(u-1)+u(v-1)$
and $u^{-1}-1=-u^{-1}(u-1)$ show that the $s_i-1$ generate the
augmentation ideal $I_H=\ker(k[H]\to k)$. Thus we have an exact
sequence with $S$ finitely generated,
\begin{equation}\label{eq:aug}
  0\longrightarrow S\longrightarrow k[H]^d
   \xrightarrow{\ e_i\mapsto s_i-1\ } I_H\longrightarrow 0 .
\end{equation}

\section{Galois extensions and second cohomology}

Keep the field characteristic $p$ fixed. From now on $\ell$ is an
arbitrary prime and $k=\F_\ell$. The freedom to take $\ell\ne p$
will be used to detect torsion of order prime to $p$.

\begin{lemma}\label{lem:bound}
There is a finite $b=b(G,p,\ell)$ such that for every e.c.\ $G$-field
$K$ of characteristic $p$, each continuous elementary abelian
$\ell$-quotient of $\Gamma_K=\Gal(K^{\sep}/K)$ has dimension at
most $b$ over $k$.
\end{lemma}

\begin{proof}
We give the boundedness argument of \cite[Lemma~3.5 and proof of
Theorem~3.7]{BK} for arbitrary $|G|$. Put
$\kappa=\max(|G|,\aleph_0)$. For each $g\in G$ choose a lift
$\tilde g$ of its action to $K^{\sep}$. In the group $P$ generated
by the lifts let $D$ be the normal closure of the elements
$\tilde g\tilde h(\widetilde{gh})^{-1}$. Then
$D\le\Gamma_K$ and $|D|\le\kappa$. Its fixed field is stable under
$P$, and the lifts act there according to the group law of $G$.
An e.c.\ $G$-field has no proper algebraic $G$-field extension,
as the minimal polynomial of any new element would acquire a root.
Thus $(K^{\sep})^D=K$, and $D$ is dense in $\Gamma_K$.

It follows that there are at most $2^\kappa$ continuous homomorphisms
$\Gamma_K\to C_\ell$, since each is determined on $D$. In particular
there are at most $2^\kappa$ cyclic extensions of degree $\ell$
in $K^{\sep}$. Such extensions can be counted up to $K$-isomorphism,
since they are normal. They have first-order codes. Use a monic
irreducible $f$ of degree $\ell$ and require it to have $\ell$ distinct
roots in $K[T]/(f)$. All operations there are given in the power basis
by the coefficients of $f$. Two codes $f,f'$ give the same extension
exactly when $f'$ has a root in $K[T]/(f)$.

If there were no uniform finite bound, compactness would allow us
to name more than $2^\kappa$ pairwise inequivalent codes in a single
e.c.\ $G$-field. Hence the number is uniformly bounded. Each extension
accounts for exactly $\ell-1$ nonzero characters, by identifying its
Galois group with $C_\ell$. The continuous character space thus has
uniformly bounded finite dimension $b$. Characters of a profinite
elementary abelian quotient separate points, by passage to finite
quotients, and pull back injectively to this space. Thus the quotient embeds into the dual of a vector space of dimension
at most $b$.
\end{proof}

For a $k[G]$-module $M$, give its full linear dual
\[
 M^*=\Hom_k(M,k),\qquad (g f)(m)=f(g^{-1}m),
\]
the topology of pointwise convergence. It is a product of copies of
the finite discrete field $k$, indexed by a basis of $M$, and $G$
acts by continuous automorphisms. We take ordinary group cohomology
of the discrete group $G$, so $H^i(G,A)=\Ext^i_{k[G]}(k,A)$.
The topology on $M^*$ enters through Galois theory.

\begin{proposition}\label{prop:small}
For every $k[G]$-module $M$, each class in $H^2(G,M^*)$ is in the
image of $H^2(G,B)$ for some $G$-submodule $B\subseteq M^*$ of
dimension at most $b$.
\end{proposition}

\begin{proof}
Put $A=M^*$. Represent the class by an extension
\begin{equation}\label{eq:ext}
  1\longrightarrow A\longrightarrow E
  \xrightarrow{\pi}G\longrightarrow 1 .
\end{equation}
Explicitly, for a normalized cocycle $c$ use $A\times G$ with product
\[
 (a,g)(a',h)=(a+ga'+c(g,h),gh).
\]
For a set-theoretic section $s$ of $\pi$, the factor set
$s(g)s(h)s(gh)^{-1}$ differs from $c(g,h)$ by a coboundary, as is
seen by writing $s(g)=(a_g,g)$. Thus it
suffices to find a subgroup $E_0\le E$ mapping onto $G$ with
$\dim_k(E_0\cap A)\le b$. We construct it in two steps.

\smallskip
\noindent\emph{Realizing the kernel.}
We need a faithful action of $E$ on a field $L$ such that $A$ is
exactly the Galois group of $L/L^A$. A permutation action on variables
will do if their stabilizers in $A$ are open. Take
\[
 X=\coprod_{U\le A\ \mathrm{open}} E/U,\qquad
 L=\F_p(t_x:x\in X),
\]
with independent variables and $e(t_x)=t_{ex}$. The stabilizers in
$E$ of the distinguished cosets $U$ intersect trivially. The stabilizer
of $eU$ is $eUe^{-1}$, open in $A$ because conjugation by $e$ acts
on $A$ as $\pi(e)$. Each rational function therefore has open stabilizer
and finite orbit under $A$.

Set $F=L^A$. The polynomial whose roots are the distinct elements
of any such orbit has coefficients in $F$ and splits in $L$ with
simple roots. Thus $L/F$ is Galois. The action map
$A\to\Gal(L/F)$ is a continuous injection. Its image is compact,
hence closed, and has fixed field $F$. Galois correspondence makes
this map a topological isomorphism. Since $A$ is normal in $E$, the
action on $F$ factors through $G$.

\smallskip
\noindent\emph{Restricting lifts.}
Extend $F$ to an e.c.\ $G$-field $K$ and embed $L$ over $F$ in
$K^{\sep}$, which is possible by separability. Consider
\[
 \widetilde G_K=\{(g,\sigma)\in G\times\Aut(K^{\sep}):
       \sigma(a)=g(a)\text{ for all }a\in K\}.
\]
This group maps onto $G$ with kernel $\Gamma_K$.
For $(g,\sigma)\in\widetilde G_K$, choose any $e\in E$ over $g$.
The embedding $\sigma|_L\circ(e|_L)^{-1}:L\to K^{\sep}$ fixes $F$.
Normality of $L/F$ makes it an automorphism of $L$, hence the action
of a unique $a\in A$. Thus $ae$ is the unique element of $E$ over
$g$ acting on $L$ as $\sigma$ does. Uniqueness gives a homomorphism
$\widetilde G_K\to E$ over $G$.

Its image $E_0$ projects onto $G$, and $B=E_0\cap A$ is the image of
$\Gamma_K$ under restriction to $L$. Restriction is continuous since
pointwise stabilizers of finite subsets of $L$ are open in $\Gamma_K$.
Lemma~\ref{lem:bound} gives $\dim_k B\le b$. Conjugating by elements
of $E_0$ shows that $B$ is $G$-stable. A set-theoretic section of $E_0\to G$
now gives a factor set for \eqref{eq:ext} with values in $B$.
\end{proof}

\section{Vanishing for dual coefficients}

Here the existence of an infinite finitely generated subgroup enters.
A bound on dimensions gives a single infinite subgroup acting trivially
on all the small modules in Proposition~\ref{prop:small}. We use its
generators to impose relations that force every functional in these modules to
vanish on the original module.

\begin{lemma}\label{lem:enlarge}
Suppose $G$ contains an infinite finitely generated subgroup $H$.
For every $k[G]$-module $M$ there is an inclusion $M\subseteq N$
such that
\begin{enumerate}
\item the restriction $N^*\to M^*$ vanishes on every $G$-submodule
of dimension at most $b$,
\item $H^2(G,N^*)\to H^2(G,M^*)$ is surjective.
\end{enumerate}
\end{lemma}

\begin{proof}
Intersect the kernels of all homomorphisms
$H\to\GL_i(k)$ for $1\le i\le b$, taking the intersection to be
$H$ if $b=0$. Since $k$ is finite and $H$ is finitely generated,
there are only finitely many such homomorphisms. Their common kernel
$J$ has finite index in $H$, so it is infinite and is finitely generated
by Schreier's lemma.
Let $h_1,\ldots,h_t$ generate $J$.

Put $R=k[G]$. Adjoin to $M$ free $R$-module generators
$x_{m,1},\ldots,x_{m,t}$ for each $m\in M$, and impose the relations
\begin{equation}\label{eq:adjoin}
       m=\sum_{j=1}^t(h_j-1)x_{m,j}\qquad(m\in M).
\end{equation}
Call the resulting module $N$. The left $R$-linear map
\begin{equation}\label{eq:column}
 R\longrightarrow R^t,\qquad
 a\longmapsto \big(a(h_1-1),\ldots,a(h_t-1)\big)
\end{equation}
is injective. Indeed, the support of a kernel element is finite and
invariant under right multiplication by the infinite group $J$, hence
empty. In a combination of the relations \eqref{eq:adjoin} that
cancels all new variables, the coefficient for each $m$ therefore
vanishes separately. This proves $M\hookrightarrow N$.

If $B\subseteq N^*$ is a $G$-submodule of dimension at most $b$,
then $J$ acts trivially on $B$ by construction. For $f\in B$ and $x\in N$ we have
$f((h_j-1)x)=(h_j^{-1}f-f)(x)=0$. Thus $f$ vanishes on $M$ by
\eqref{eq:adjoin}. This proves the first assertion.

For the second, $Q=N/M$ is a direct sum of cokernels of
\eqref{eq:column}. It has a free resolution of length one.
Taking $k$-linear duals gives an injective resolution of $Q^*$ of
length one. Indeed, the dual of a free module is a product of
copies of $R^*$, and the functor
\[
       \Hom_R(V,R^*)\simeq\Hom_k(V,k)
\]
is exact. The isomorphism evaluates at $1$ and its inverse sends
$\lambda$ to the map assigning to $v$ the functional
$g\mapsto\lambda(g^{-1}v)$ on the basis $G$. Products preserve
exactness. Thus $H^3(G,Q^*)=0$, and the cohomology sequence of
$0\to Q^*\to N^*\to M^*\to 0$ gives the asserted surjection.
\end{proof}

\begin{proposition}\label{prop:vanish}
If $G$ contains an infinite finitely generated subgroup, then for
every subgroup $U\le G$, every prime $\ell$ and every
$k[U]$-module $V$ with $k=\F_\ell$,
\[
                   H^2(U,V^*)=0 .
\]
In particular $G$ is torsion-free.
\end{proposition}

\begin{proof}
For $U=G$, take $M=V$ in Lemma~\ref{lem:enlarge}. Every class in
$H^2(G,N^*)$ comes from some $B$ as in Proposition~\ref{prop:small}.
The composite $B\to N^*\to M^*$ is zero, so the surjection in the
lemma is zero.

For general $U$, apply this result to $M=k[G]\otimes_{k[U]}V$.
Its dual is coinduced from $V^*$. Explicitly, for every $k[G]$-module
$P$ there is a natural isomorphism
\[
 \Hom_{k[G]}(P,M^*)\simeq\Hom_{k[U]}(P,V^*).
\]
It evaluates on $1\otimes v$, and its inverse sends $\varphi$ on
the right to the map $z\mapsto[g\otimes v\mapsto\varphi(g^{-1}z)(v)]$.
Taking a free $k[G]$-resolution of $k$, which stays free over $k[U]$,
gives $H^2(U,V^*)\simeq H^2(G,M^*)=0$.

If $G$ had torsion, it would contain a subgroup $U$ of some prime
order $\ell$. Taking $V=k$ with trivial action contradicts the
nonzero class in $H^2(C_\ell,\F_\ell)$ given by the nonsplit
central extension $C_{\ell^2}\to C_\ell$.
\end{proof}

\section{From dual coefficients to freeness}

Return to $k=\F_p$ and the infinite finitely generated subgroup
$H\le G$. Write $R=k[H]$. To prove that $I_H$ is projective, we
would like to split \eqref{eq:aug}. Proposition~\ref{prop:vanish}
gives vanishing with dual coefficients, whereas $S$ in that
presentation need not be given as a dual. Finite presentation
lets us pass from a solution in $S^{**}$ to one in $S$.

\begin{proof}[Proof of Theorem~\ref{th:local}]
Consider the inclusion $\iota:S\to S^{**}$ by evaluation. Here we
regard $S^*$ as an algebraic module when taking its dual again.
Dimension shifting along $0\to I_H\to R\to k\to0$, followed by
Proposition~\ref{prop:vanish} with $U=H$ and $V=S^*$, gives
\[
   \Ext_R^1(I_H,S^{**})\simeq H^2(H,S^{**})=0 .
\]
By \eqref{eq:aug}, $\iota$ extends to an $R$-map $R^d\to S^{**}$.

Choose generators $a^1,\ldots,a^r$ of $S$ by
Proposition~\ref{prop:fp}, and write $a^j=\sum_i a^j_i e_i$.
The images $z_i$ of the basis vectors under the extension solve
\begin{equation}\label{eq:solve}
         \sum_{i=1}^d a^j_i z_i=\iota(a^j)
                \quad (1\le j\le r).
\end{equation}
Consider the $k$-linear map
\[
 T:S^d\longrightarrow S^r,\qquad
 (y_i)_i\longmapsto \left(\sum_i a^j_i y_i\right)_j .
\]
Its double dual is given by the left sides of \eqref{eq:solve}
on $(S^{**})^d$. Indeed the double dual of the action of $g$ is
the action of $g$ on $S^{**}$, since the contragredient uses inversion
twice, and both sums are finite. If $(a^j)_j$ were outside the image
of $T$, some $k$-linear functional on $S^r$ would vanish on the image
and be nonzero on $(a^j)_j$. For such a functional $\lambda$, equation~\eqref{eq:solve} would give
\[
  0= (z_i)_i(T^*\lambda)=T^{**}((z_i)_i)(\lambda)
    = \lambda((a^j)_j)\ne 0 .
\]

Choose $(y_i)_i$ with $T((y_i)_i)=(a^j)_j$. The $R$-linear map
$R^d\to S$ sending $e_i$ to $y_i$ fixes each $a^j$, hence restricts
to the identity on $S$. This splits \eqref{eq:aug}. Consequently
$I_H$ is projective and $\cd_k H\le 1$.

By Proposition~\ref{prop:vanish}, $H$ is torsion-free. Dunwoody's
dimension-one theorem \cite{D}, in the form stated in
\cite[Theorem~2.5]{Kap}, says that a torsion-free group of
cohomological dimension at most one over a nonzero commutative
ring with identity is free. Taking the ring to be $\F_p$ proves
the theorem.
\end{proof}

\section{The positive cases}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
For finite $G$, Hoffmann and Kowalski \cite[Definition~2.1 and
Theorem~2.10]{HK} give a model companion in precisely the language
of a field equipped with a $G$-action. For a free group of finite
rank we recall the geometric axioms of \cite[Section~7]{Sj}, including
an open condition to handle inequations.

Write $\sigma_1,\ldots,\sigma_d$ for the free generators. Require
$K$ to be algebraically closed. For irreducible affine varieties
over $K$ of the form
\[
 V,\qquad W\subseteq V\times V^{\sigma_1}\times\cdots\times V^{\sigma_d},
\]
where superscripts act on coefficients, assume that $W$ projects
dominantly onto each individual factor. Require every nonempty
principal open of $W$ over $K$ to contain a point of the form
$(a,\sigma_1a,\ldots,\sigma_da)$ with $a\in V(K)$.

These conditions give a first-order scheme. Fix the numbers of
coordinates, equations and degree bounds and quantify over the
coefficients. Having one geometric irreducible component is
constructible in these affine parameter spaces by \cite[Tag~055B]{Stacks}.
By constructibility of images, dominance onto an irreducible factor
is equivalent to the image containing a nonempty principal open of
that factor. Include polynomials witnessing these opens among the
parameters in the antecedent, allowing all degree bounds in the
scheme.

An e.c.\ $G$-field is algebraically closed since the generators extend
independently to its algebraic closure. Take a generic point
$(a,b_1,\ldots,b_d)$ of $W$ over $K$ in an algebraically closed
overfield of infinite transcendence degree over $K$. Dominance gives
isomorphisms $K(a)\to K(b_i)$ extending $\sigma_i$ and taking $a$
to $b_i$. Extend each to an automorphism of the overfield by matching
transcendence bases and extending to algebraic closures. Freeness
gives an action, and existential closedness gives the required point
in any prescribed nonempty principal open.

Conversely, given a system with a solution in an extension, introduce
variables for intermediate translates in each word, writing inverse
steps as forward equations. The system becomes a constructible
condition on a tuple $(a,\sigma_1a,\ldots,\sigma_da)$. Take $V$ and
$W$ to be the loci over $K$ of the first block and of the whole
tuple of a solution. The projection closures are the indicated
translates of $V$, and the constructible condition contains a
nonempty principal open of $W$ because it holds at the generic point.
The scheme gives a solution in $K$. This proves elementarity in the
free case. Both positive results restrict to each characteristic
by preservation of characteristic under extensions.
\end{proof}

\end{document}